\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amsthm,amssymb}

\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\F}{\mathbb F}

\title{Sharp second terms and critical curves for\\ complete-host multicolor Ramsey numbers}
\author{RequireBuzz}
\date{}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\begin{document}
\maketitle
\begin{abstract}
We study colorings of complete graphs with $k$ red colors forbidding $B$ and $p$ blue colors forbidding $K_{m,n}$. We answer the Wang--Song--Li--Liu second-term question for $B=K_{3,3}$ and all fixed color counts and root sizes. For $B=K_{2,s}$ we prove the sharp second term in several fixed-parameter regimes and give explicit square-root bounds in the others. For both red targets, when $k$ and $n$ grow at the critical relative rate, we determine the limiting Ramsey number divided by $n$. The two constructions use almost-regular sparse overlays and algebraic palettes with few local collisions.
\end{abstract}

\section{Statements}
Write $r_{k,p}(B;K_{m,n})$ for the least $N$ such that every coloring of the edges of $K_N$ has a copy of $B$ in one of $k$ specified red colors or a copy of $K_{m,n}$ in one of $p$ specified blue colors. Copies need not be induced. In particular the host is not a bipartite graph. Let
\[
 (a,\beta)=
 \begin{cases}(\sqrt{s-1},1/2)& B=K_{2,s},\ s\ge2,\\
 (1,2/3)&B=K_{3,3}.
 \end{cases}
\]
We always fix the blue count $p$, the root size $m$, and, when applicable, $s$.

\begin{theorem}[Sparse red regime]\label{sparse}
Set $x=p^m n$. For $B=K_{3,3}$ and every positive $k=o(n^{1/3})$,
\[
 r_{k,p}(B;K_{m,n})=x+(1+o(1))kmx^{2/3}.
\]
For $B=K_{2,s}$ and $k\to\infty$ with $k=o(\sqrt n)$ the analogous second term is $(1+o(1))km\sqrt{(s-1)x}$. For fixed positive $k$, put
\[
 L_{p,1}=0,\qquad L_{p,m}=p^{m-1}\{m(1-1/p)-2\}+2\quad(m\ge2).
\]
Then
\begin{align*}
 x+(kma-\sqrt p\,L_{p,m}+o(1))\sqrt{x}
 &\le r_{k,p}(K_{2,s};K_{m,n})\\
 &\le x+(kma+o(1))\sqrt{x}.
\end{align*}
The constants agree for $p=1$, $m\le2$, and $(p,m)=(2,3)$.
\end{theorem}

\begin{theorem}[Unequal blue targets]\label{un}
For the red target $K_{3,3}$, fix $k$ and replace the blue targets by $K_{m,n_i}$ with $n_i=\lfloor\theta_i n\rfloor$, where all $\theta_i>0$ are fixed. With $x=(\sum_i n_i^{1/m})^m$, the resulting Ramsey number is $x+(1+o(1))kmx^{2/3}$.
\end{theorem}

\begin{theorem}[Critical curve and dense endpoint]\label{crit}
For either target suppose $k/n^{1-\beta}\to\kappa\in(0,\infty)$. Then $r_{k,p}(B;K_{m,n})/n\to x_\kappa$, where $x_\kappa$ is the unique solution
\[
 x_\kappa(1-a\kappa/x_\kappa^{1-\beta})^m=p^m,\qquad
 x_\kappa>(a\kappa)^{1/(1-\beta)}.
\]
If $k\gg n^{1-\beta}$, then $r_{k,p}(B;K_{m,n})\sim(ak)^{1/(1-\beta)}$.
\end{theorem}

Wang, Song, Li and Liu \cite{WSLL} asked for red bipartite graphs $B$ with $\operatorname{ex}(N,B)\sim cN^{2-\alpha}$ for which the second term in this complete-host problem equals $(1+o(1))2ckm(p^m n)^{1-\alpha}$. Theorem~\ref{sparse} gives this for $K_{3,3}$ and establishes the stated regimes for $K_{2,s}$. The case $m=1$ for fixed colors is known from \cite{WSLL}, and the two-color cases $K_{2,s},m=2$ and $K_{3,3},m\le3$ are known from \cite{WLL}. We do not claim a solution for all $B$ or for the remaining fixed-parameter $K_{2,s}$ cases. The algebraic graphs and the dense all-red endpoint use classical constructions. The new critical assertion concerns their simultaneous use with a positive blue palette fraction.

\section{Extremal upper bounds}
The Kővári--Sós--Turán bound and Füredi's $K_{3,3}$ result \cite{F33} bound the mean degree of each red graph by $(a+o(1))N^\beta$. For $K_{2,s}$ this also follows from $\sum_v\binom{\deg(v)}2\le (s-1)\binom N2$. Across the $p$ colors and $N$ vertices the average blue degree is at least $(N-1-k(a+o(1))N^\beta)/p$. Count blue stars with $m$ leaves by discrete convexity of $\binom{d}{m}$ and divide by $p\binom Nm$. In the sparse regime some common neighborhood has size at least
\[
 (N-kmaN^\beta)/p^m+o(kN^\beta).
\]
At $N=(x+o(1))n$ in the critical regime with $x>(a\kappa)^{1/(1-\beta)}$, the leading size is at least
\[
 \frac{N}{p^m}(1-ka/N^{1-\beta})^m+o(N).
\]
The expression defining $x_\kappa$ is strictly increasing from zero to infinity on its stated domain. Taking $x>x_\kappa$ proves the upper critical bound. For $N$ asymptotic to $(1+\eta)(ak)^{1/(1-\beta)}$ with fixed $\eta>0$ in the dense regime, a positive constant fraction of $N$ suffices since $N\gg n$.

For unequal blue sizes, if color $i$ avoids its target then the same star count separately gives average degree at most $n_i^{1/m} N^{1-1/m}+O(1)$. Summing across colors yields $N-N^{1-1/m}x^{1/m}\le(k+o(1))N^{2/3}$. At $N=x+(km+\eta)x^{2/3}+O(1)$ the left side is $(k+\eta/m+o(1))x^{2/3}$. This proves the upper bound of Theorem~\ref{un}.

\section{Algebraic palettes and their red cores}
For $K_{2,s}$ choose primes $q\equiv1\pmod{s-1}$, and let $H$ be the subgroup of $\F_q^\times$ of order $s-1$. There are $M=(q^2-1)/(s-1)$ nonzero vectors modulo $H$. Label a pair by the coset of its nonzero dot product, and leave zero products exceptional. Each label has maximum degree $q$ and minimum degree at least $q-1$. Two independent representatives have at most $(s-1)^2$ solutions to the two dot-product constraints, then divided by $s-1$; distinct dependent classes have none. Thus each label is $K_{2,s}$-free (the classical Füredi construction \cite{F2s}). There are $Q=(q-1)/(s-1)\sim M^{1/2}/a$ labels. Each root has $O_s(q)$ exceptional neighbors. A label collision at roots $u,v$ forces $(u-hv)\cdot w=0$ for some $h\in H$, hence gives only $O_s(q)$ candidate vertices.

For $K_{3,3}$ take $M=q^2(q-1)$ vertices $(u,\lambda)\in \F_{q^2}\times\F_q^\times$ and use the $Q=q-1$ nonzero labels $N(u+v)/(\lambda\mu)$, for the field norm $N$; $u+v=0$ is exceptional. Each label graph is a projective norm graph of the form in \cite{ARS}, with degrees $q^2-1$ or $q^2-2$. In the same label two distinct roots with equal first coordinate have no common neighbor. Otherwise the first coordinate $z$ of any common neighbor must satisfy $N((z+u)/(z+v))=\lambda/\mu$, leaving at most $q+1$ choices and one second coordinate for each. For three distinct first coordinates use $y=(z+u_2)/(z+u_1)$; the two norm equations are $N(y)=\lambda_2/\lambda_1$ and $N(Ay+B)=\lambda_3/\lambda_1$, where $A=(u_3-u_1)/(u_2-u_1)$ and $B=1-A$ are nonzero. Subtracting the first norm contribution produces a nontrivial linear trace equation. On its affine line the norm is quadratic with nonzero leading coefficient (the norm of the nonzero direction), so there are at most two choices. Thus every label avoids $K_{3,3}$. Exceptional degrees are at most $q-1$. For a collision between nonexceptional labels at two roots, the ratio equation bounds $z$ as before, but any second coordinate is possible; the total is $O(q^2)=o(M)$. Here $Q\sim M^{1/3}$.

For either palette one label supplies nearly $aM^\beta$ degree uniformly and codegrees $o(M^\beta)$. For every sufficiently large $N$, choose such $M\ge N$ with $M/N\to1$ by the prime number theorem in a fixed progression (or the ordinary prime number theorem). A uniformly chosen induced $N$-vertex subgraph retains degrees $(1+o(1))aN^\beta$ simultaneously: conditional on retaining the tested vertex, its degree is hypergeometric with mean $(1+o(1))aN^\beta$, and a Chernoff bound and union bound suffice. The codegrees do not increase. Denote these cores by $F_N$.

\section{Sparse overlays}
Put $D=aN^\beta$ and assume $kD=o(N)$. Take $k$ independent uniform vertex permutations of $F_N$ on $K_N$. For any fixed set $X$ of $m$ roots, condition on its inverse images in every copy. The sets $U_i$ of red neighbors outside $X$ are independent uniform subsets of $N-m$ points with sizes $(m+o(1))D$ uniformly; this follows from the core degrees, codegrees and the first two inclusion-exclusion terms. Reveal each $U_i$ by sampling its points without replacement. Conditional on the history, the chance of hitting a point from an earlier copy is at most a deterministic $p_0=O(kD/N)$. With $T=\sum_i|U_i|=(m+o(1))kD$, the probability of at least $\ell$ such repetitions is at most $\binom T\ell p_0^\ell$. Taking
\[
 \ell=\left\lceil T\max\{\sqrt{p_0},\sqrt{\log N/(kD)}\}\right\rceil
\]
gives $\ell=o(T)$ and failure probability $o(N^{-m})$, since $T\gg\log N$ and $eTp_0/\ell\to0$. The union bound holds over all $X$. Assign overlapping edges to the first containing copy. The union is unchanged and each red color is a subgraph of its core. This proves that the red-neighbor union has size $L_X=(m+o(1))kD$ for all roots, both for fixed $k$ and for growing $k$ in the sparse regime.

If a blue basis coloring has every blue common neighborhood of size at most $N/p^m+E_N$, randomly permute the entire red configuration independently of it, with red winning on overlaps. For fixed roots and a fixed blue common neighborhood, conditional on the root preimage, the lost points are hypergeometric, with mean equal to its size times $L_X/(N-m)$. Hoeffding's bound and a union bound give simultaneous deviation $O(\sqrt{kD\log N})=o(kD)$. The remaining blue common neighborhoods are therefore of size at most
\[
 \frac{N-kmD}{p^m}+E_N+o(kD),
\]
whenever $E_N=o(N)$ and $E_NkD/N=o(kD)$. For $K_{3,3}$ an independent uniform coloring has $E_N=O(\sqrt{N\log N})=o(D)$ by binomial tails over all root sets and colors. For unequal blue targets, after fixing the red union, color remaining edges independently with probabilities $\pi_i=n_i^{1/m}/\sum_j n_j^{1/m}$. For fixed roots the expected common neighborhood is $(N-kmD+o(D))\pi_i^m$, with the same concentration since distinct candidate vertices use disjoint edges. Taking $N=x+(km-\eta)x^{2/3}+O(1)$ for fixed $\eta>0$ avoids the targets and proves Theorem~\ref{un}.

\section{Blue bases at the square-root boundary}
The one-color basis is trivial. For fixed $p\ge2$, choose primes $q\equiv1\pmod{2p}$, let $H$ be the index-$p$ subgroup of $\F_q^\times$, and use $M=p(q+1)$ vertices given by nonzero vectors modulo $H$. Color pairs of distinct directions by the coset of their determinant, and pairs in a single direction arbitrarily. This is Mathon's determinant coloring \cite{Mathon}; it is symmetric because $-1\in H$. For one root the common-neighbor count in a fixed color is at most $q+O(p)=M/p+O(p)$. For two roots in different directions, invertibility of the two determinant forms gives at most $(q-1)/p+O(p)=M/p^2+O(p)$ candidates in each color. Distinct roots in the same direction never share a neighbor outside that direction in any given color.

For $m$ distinct root directions, each candidate direction outside the root directions affords precisely one candidate vertex in a given color if its $m$ nonzero determinant cosets agree, and none otherwise. In a multiplicative character $\chi$ of order $p$, the equality indicator is the Fourier sum over exponent vectors $(a_1,\ldots,a_m)$ with $\sum a_i=0\bmod p$, divided by $p^{m-1}$. The zero term counts $q+O_m(1)$ directions. For a term with support size $r\ge2$, move one of its root directions to infinity. The scalar contribution from the candidate representative cancels by the zero exponent sum. The remaining $r-1$ distinct linear factors have nonzero exponents modulo $p$ and give a polynomial that is not a $p$-th power, so the Weil character bound gives $(r-2)\sqrt q+O_m(1)$ for the term. The support-size sum is $p^{m-1}m(1-1/p)$, and $p^{m-1}-1$ vectors are nonzero. This gives total error at most
\[
 \frac{L_{p,m}}{p^{m-1/2}}\sqrt M+O_{p,m}(1).
\]
Repeated directions contribute only $O_{p,m}(1)$ candidates. Choose $M\ge N$ with $M-N=O(N/\log^3 N)$ by the standard fixed-modulus prime number theorem with remainder. For a fixed root set and color, under uniform deletion of $M-N$ vertices, condition on retaining the roots. The remaining common-neighbor expectation scales by $(N-m)/(M-m)$ and its deviation is $O(\sqrt{(M-N)\log M})=o(\sqrt N)$ simultaneously for all retained roots by hypergeometric concentration. This also covers zero deletions. The resulting basis has $E_N\le L_{p,m}\sqrt N/p^{m-1/2}+o(\sqrt N)$. This error vanishes at the stated fixed-parameter square-root scale when $L_{p,m}=0$, and is $o(kD)$ whenever $k\to\infty$. Applying the overlay and taking the nearest integer below $x+(kma-\sqrt p\,L_{p,m}-\eta)\sqrt x$ in the fixed case, or $x+(1-\eta)kma x^\beta$ in the growing case, proves the lower bounds of Theorem~\ref{sparse}; the expansion is valid because $k x^\beta=o(x)$.

\paragraph{An independent binary construction.}
The Paley and complementary graphs give a binary basis for two roots by the quadratic character identity $\sum_v\chi(v-u)\chi(v-w)=-1$ for $u\ne w$. For three roots one can avoid any cubic character estimate by doubling the Paley vertices. On $(u,\epsilon)$ color distinct pairs by $\epsilon\eta P_{uv}$, where $P_{uv}=\chi(v-u)$ off the diagonal and $P_{uu}=1$; $\chi$ is quadratic on a field of prime order $q\equiv1\bmod4$. Two roots with opposite signs at the same base forbid a common neighbor. With three distinct bases write $s_i=\epsilon_i P_{u_i v}$. The agreement indicator for any candidate base is $(1+s_1s_2+s_1s_3+s_2s_3)/4$. For each color, agreement permits one candidate sign. Pair correlations are $O(1)$, so each color has at most $q/4+O(1)$ common neighbors on $2q$ points. The same deletion interpolation gives the needed $o(\sqrt N)$ error.

\paragraph{An obstruction specific to the Mathon basis.}
For $p\ge3$, choose three root directions $(1,0),(0,1),(1,1)$ and vary their scalar cosets. For each prescribed blue color, the common-neighbor counts outside the root directions include all
\[
 C(A,B)=\#\{z:z\in A,\ 1-z\in B\}
\]
for cosets $A,B$ of $H$: normalize a candidate's second coordinate via the first determinant condition, then the other two determinant conditions give the indicated cosets, adjustable by the root scalars. Their mean is $(q-2)/p^2$. The $(\chi,\chi)$ Fourier coefficient of the deviations is $J(\chi,\chi)=\sum_z\chi(z)\chi(1-z)$, of modulus $\sqrt q$ by the Gauss-sum identity; $\chi$ and $\chi^2$ are nontrivial. Since the deviations sum to zero, their maximum positive value is at least $\sqrt q/(2p^2)$. Thus this construction cannot supply an $o(\sqrt M)$ one-sided error for $m=3$ when $p\ge3$. Uniformly deleting $o(M/\log M)$ vertices does not eliminate this excess with high probability, by the same hypergeometric concentration conditional on retaining the witnessing roots. This is a limitation of this coloring, not of the Ramsey formula in general.

\section{Critical palettes and the dense regime}
Use all nonexceptional labels of either algebraic palette on $M$ points. Assign $k<Q$ labels individually to red colors, and the others to balanced blue groups, via a uniform permutation of the labels. Color exceptional edges in a single blue color. For every fixed $m$ roots only $o(M)$ candidates are exceptional or have a repeated label, uniformly by the palette estimates above. A good candidate belongs to the common neighborhood of a blue group of size $b$ with probability $(b)_m/(Q)_m$. The maximum expectation is at most $M((1-k/Q)/p)^m+o(M)$. Swapping two labels changes the common-neighbor count of fixed roots and color by $O(M/Q)$ using the label degree bound. Under exposure of the uniform permutation, two conditional completions can be coupled by a single swap, so the same bound controls Doob differences. Azuma's inequality and a union bound over all roots and colors give simultaneous upward deviations $O(M\sqrt{\log M/Q})=o(M)$. Choose $M\sim xn$ for any $(a\kappa)^{1/(1-\beta)}<x<x_\kappa$, using the prime number theorem as above. Then $k/Q\to a\kappa/x^{1-\beta}<1$ and the maximal blue common-neighbor count is less than $n$. This proves the critical lower bound.

For the dense regime, take $Q\sim (1-\eta)k$, where $\eta>0$ is fixed, and use all $Q$ labels as separate red colors. The exceptional graph has components of size $O(q)$: each dot-product direction is joined only to its perpendicular direction (possibly itself), and each norm fiber only to its negative (possibly itself). Any such component can be colored with $O(\sqrt q)$ colors avoiding $C_4$. For a prime $r$ of appropriate size $O(\sqrt q)$ embed its vertices in $\F_r^2$ and label the edge $(b,c),(b',c')$ by $c+c'-bb'$. Two different roots have at most one common neighbor in any color: subtracting their two linear equations either determines the candidate first coordinate, and then the second, or shows inconsistency. These colors can be reused across components since the forbidden graphs are connected and contain $C_4$. There are enough unused red colors since $Q\asymp q$ and $O(\sqrt q)=o(k)$. This leaves no blue edges. Now $M\sim(a(1-\eta)k)^{1/(1-\beta)}$, so let $\eta$ decrease to zero.

\noindent AI tools used: ChatGPT
\end{document}